\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{float,etoolbox}
\usepackage{hyperref}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\hypersetup{colorlinks=true,linkcolor=inkblue,citecolor=softteal,urlcolor=inkblue,
 pdfauthor={Eren Ercan},bookmarksnumbered=true,bookmarksdepth=2}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\AtBeginEnvironment{theorem}{\samepage}
\AtBeginEnvironment{corollary}{\samepage}
\AtBeginEnvironment{proposition}{\samepage}
\AtBeginEnvironment{lemma}{\samepage}
\AtBeginEnvironment{example}{\samepage}
\author{Eren Ercan}
\date{}
\newcommand{\addressline}{\par\medskip
\noindent Eren Ercan\quad\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}\par}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\newcommand{\contents}{\par\medskip\noindent\begin{minipage}{\linewidth}
\small\pdfbookmark[1]{Contents}{front-contents}\tableofcontents
\end{minipage}\par\smallskip}
\newcommand{\pfat}[1]{\hyperref[proof:#1]{\ref*{#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{proof:#1}\ignorespaces}

\newcommand{\dd}{\,d}

\newcommand{\one}{\mathbf 1}

\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\RR}{\mathcal R}

\newcommand{\pp}{\mathcal P}
\title{The Dragnev--Legg--Orive conjecture\\and the hardest shifted absolute values}
\hypersetup{pdftitle={The Dragnev-Legg-Orive conjecture and the hardest shifted absolute values}}
\begin{document}
\maketitle
\begin{abstract}
We determine the hardest shifts of $|x-u|$ for uniform polynomial approximation on $[-1,1]$ in every positive degree. We prove both assertions of the Dragnev--Legg--Orive conjecture. The error is concave between consecutive tips of its V-shapes, and in odd degree the centre is the unique maximum, with relative deficit at least $u^2/200$. In even degree $m$ the only global maxima are the two peaks adjacent to zero. Their height is $\beta/(m-1)+O(m^{-3})$ for Bernstein's constant $\beta$. Convex $1$-Lipschitz functions within relative deficit $\delta$ of the maximum lie within $O(\sqrt\delta)$ of one extremizer, uniformly in the degree. We classify all extremizers under a bound on the variation of the derivative and their moment-matching laws. At each fixed degree a near-maximal expectation gap controls both laws in Wasserstein distance, even with moment errors. The proof combines angular comparisons with finite integer certificates.
\end{abstract}

\section{Moving the corner}
Let $\pp_m$ be the real polynomials of degree at most $m$. Put
\[
  F_u(z)=|z-u|,\qquad E_m(u)=\dist_\infty(F_u,\pp_m),\qquad
  e_m=E_m(0),
\]
on $[-1,1]$. A V-shape consists of two adjacent affine pieces of $E_m$ with negative and positive slopes, meeting at a tip. Dragnev, Legg and Orive \cite{dlo} proved that there are $m-1$ such tips for $m\ge1$. They proved Shekhtman's conjecture that zero is a local maximum in odd degree. The conjecture following their Theorem 3.4 asks for concavity outside the V-shapes and an absolute maximum at zero in odd degree.

\begin{theorem}\label{conjecture}
For $m\ge1$, $E_m$ is concave on each closed interval between successive tips, including $-1,1$ as outer boundaries. Outside the closed V-shapes in $(-1,1)$, $E_m''<0$. For odd $m$,
\[
               E_m(u)\le e_m(1-u^2/200)\qquad (|u|\le1).
\]
\end{theorem}

\begin{figure}[H]\centering
\begin{tikzpicture}[x=10.6cm,y=30cm]
\fill[ice](0,0)rectangle(.2,.074);
\draw[ax](-.016,0)--(1.052,0)node[right]{$u$};
\draw[ax](0,-.003)--(0,.083)node[left]{$E_5$};
\draw[navy,dashed](0,.067621)--(1.01,.067621)node[right]{$e_5$};
\draw[sea,thick] plot coordinates {(0,0.067620) (0.005,0.067615) (0.01,0.067598) (0.015,0.067570) (0.02,0.067530) (0.025,0.067480) (0.03,0.067418) (0.035,0.067345) (0.04,0.067261) (0.045,0.067167) (0.05,0.067062) (0.055,0.066947) (0.06,0.066821) (0.065,0.066683) (0.07,0.066536) (0.075,0.066377) (0.08,0.066209) (0.085,0.066031) (0.09,0.065844) (0.095,0.065649) (0.1,0.065443) (0.105,0.065228) (0.11,0.065002) (0.115,0.064769) (0.12,0.064527) (0.125,0.064278) (0.13,0.064021) (0.135,0.063755) (0.14,0.063481) (0.145,0.063198) (0.15,0.062912) (0.155,0.062618) (0.16,0.062317) (0.165,0.062008) (0.17,0.061694) (0.175,0.061375) (0.18,0.061050) (0.185,0.060720) (0.19,0.060385) (0.195,0.060043) (0.2,0.059698) (0.205,0.059350) (0.21,0.058998) (0.215,0.058641) (0.22,0.058281) (0.225,0.057916) (0.23,0.057550) (0.235,0.057182) (0.24,0.056809) (0.245,0.056436) (0.25,0.056061) (0.255,0.055686) (0.26,0.055315) (0.265,0.054941) (0.27,0.054568) (0.275,0.054194) (0.28,0.053817) (0.285,0.053445) (0.29,0.053071) (0.295,0.052698) (0.3,0.052325) (0.305,0.052121) (0.31,0.052320) (0.315,0.052521) (0.32,0.052720) (0.325,0.052919) (0.33,0.053118) (0.335,0.053318) (0.34,0.053519) (0.345,0.053719) (0.35,0.053919) (0.355,0.054118) (0.36,0.054317) (0.365,0.054516) (0.37,0.054716) (0.375,0.054917) (0.38,0.055117) (0.385,0.055317) (0.39,0.055516) (0.395,0.055715) (0.4,0.055914) (0.405,0.056115) (0.41,0.056314) (0.415,0.056508) (0.42,0.056696) (0.425,0.056877) (0.43,0.057052) (0.435,0.057218) (0.44,0.057380) (0.445,0.057533) (0.45,0.057679) (0.455,0.057814) (0.46,0.057943) (0.465,0.058060) (0.47,0.058169) (0.475,0.058267) (0.48,0.058354) (0.485,0.058431) (0.49,0.058496) (0.495,0.058551) (0.5,0.058593) (0.505,0.058621) (0.51,0.058638) (0.515,0.058640) (0.52,0.058627) (0.525,0.058602) (0.53,0.058561) (0.535,0.058504) (0.54,0.058433) (0.545,0.058345) (0.55,0.058242) (0.555,0.058121) (0.56,0.057982) (0.565,0.057828) (0.57,0.057656) (0.575,0.057465) (0.58,0.057257) (0.585,0.057029) (0.59,0.056784) (0.595,0.056520) (0.6,0.056237) (0.605,0.055935) (0.61,0.055614) (0.615,0.055273) (0.62,0.054914) (0.625,0.054535) (0.63,0.054137) (0.635,0.053719) (0.64,0.053283) (0.645,0.052826) (0.65,0.052352) (0.655,0.051859) (0.66,0.051346) (0.665,0.050816) (0.67,0.050268) (0.675,0.049703) (0.68,0.049120) (0.685,0.048520) (0.69,0.047905) (0.695,0.047273) (0.7,0.046626) (0.705,0.045964) (0.71,0.045289) (0.715,0.044600) (0.72,0.043899) (0.725,0.043185) (0.73,0.042460) (0.735,0.041725) (0.74,0.040981) (0.745,0.040227) (0.75,0.039465) (0.755,0.038697) (0.76,0.037923) (0.765,0.037143) (0.77,0.036358) (0.775,0.035570) (0.78,0.034780) (0.785,0.033989) (0.79,0.033200) (0.795,0.032410) (0.8,0.032244) (0.805,0.032333) (0.81,0.032423) (0.815,0.032512) (0.82,0.032602) (0.825,0.032692) (0.83,0.032781) (0.835,0.032870) (0.84,0.032960) (0.845,0.033050) (0.85,0.033139) (0.855,0.033229) (0.86,0.033319) (0.865,0.033408) (0.87,0.033498) (0.875,0.033587) (0.88,0.033677) (0.885,0.033767) (0.89,0.033841) (0.895,0.033863) (0.9,0.033824) (0.905,0.033716) (0.91,0.033533) (0.915,0.033265) (0.92,0.032903) (0.925,0.032436) (0.93,0.031851) (0.935,0.031137) (0.94,0.030278) (0.945,0.029256) (0.95,0.028055) (0.955,0.026652) (0.96,0.025025) (0.965,0.023148) (0.97,0.020992) (0.975,0.018523) (0.98,0.015705) (0.985,0.012494) (0.99,0.008844) (0.995,0.004700) (1,0.000000)};
\foreach \x/\y in {.305/.052121,.8/.032244}{
\draw[rust,densely dotted](\x,0)--(\x,\y);
\fill[rust](\x,\y)circle(1.65pt);}
\draw[navy,thin](.2,.001)--(.2,-.001)node[below]{$1/5$};
\node[below] at(0,0){$0$};\node[below] at(1,0){$1$};
\node[rust,anchor=west] at(.362,.023){tips};
\draw[rust,->](.35,.024)--(.307,.049);
\draw[rust,->](.43,.023)--(.789,.032);
\fill[sea](.515,.05864)circle(1.65pt);
\node[sea]at(.672,.081){second peak};
\draw[sea,->](.595,.078)--(.52,.0605);
\end{tikzpicture}
\caption{The positive half of the degree-five error curve, drawn by numerical minimax approximation. Concavity controls one arc at a time. The shaded interval admits a separate comparison with the next degree. The height of the later peaks is the global question.}
\end{figure}

\newpage
\contents
\begin{table}[H]\centering\small
\pdfbookmark[1]{Table of results}{front-results}
\caption{Table of results. The numbers lead to the proofs.}\label{tab:results}
\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.108\linewidth}@{}}
\toprule
Setting & Conclusion & Proofs\\
\midrule
Odd degree, all arcs & Global maximum at zero for odd degree. Concavity between tips in all degrees. & \pfat{conjecture}\\
Even degree & Only the first peak on each side wins. Height $\beta/(m-1)+O(m^{-3})$. & \pfat{winner}, \pfat{localization}\\
Extremal problems & Convex stability in every degree. All extremizers with bounded variation of the derivative and their laws. & \pfat{convex}, \pfat{extreme}, \pfat{dualstable}\\
Local comparison & Endpoint derivatives and a gap between degrees. & \pfat{ratio}, \pfat{gap}\\
Odd degrees & Translation and an integer comparison for $m\arcsin u\ge1$. & \pfat{transfer}, \pfat{rectangle}\\
Even degrees & Two test values exclude all competing peaks. A folded measure controls the second corner. & \pfat{barriers}, \pfat{twocorners}, \pfat{fold}\\
Centred errors & Explicit convergence rate for Bernstein's constant. & \pfat{rate}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{corollary}\label{convex}
For odd $m$ every convex $1$-Lipschitz function $f$ on $[-1,1]$ satisfies
\[
               \dist_\infty(f,\pp_m)\le e_m .
\]
Equality holds precisely for $f(z)=|z|+c$. More quantitatively, if the distance is at least $(1-\delta)e_m$ then
\[
           \inf_c\|f-|\cdot|-c\|_\infty\le\sqrt{200\delta}.
\]
The exponent $1/2$ is optimal. Over pairs of probability measures on $[-1,1]$ agreeing in moments through $m$, the largest difference of expectations of such functions is $2e_m$.
\end{corollary}
\begin{proof}\proofmark{convex}
Take half the second derivative measure on $(-1,1)$ and add masses $(1+f'_+(-1))/2$ at $-1$ and $(1-f'_-(1))/2$ at $1$. This gives a probability $\nu$ with $f=c+\int F_u\dd\nu(u)$, by comparing slopes. The distance seminorm is at most $\int E_m(u)\dd\nu(u)$, so $\int u^2\dd\nu\le200\delta$. Use $\|F_u-F_0\|_\infty\le |u|$ and Cauchy--Schwarz. For $m=1$, $F_u$ has relative deficit $u^2$ and distance $|u|$ from the translates of $F_0$ by constants.

The expectation bound follows by subtracting an approximant. To attain it, take an alternating signed measure of total variation one on the contacts of the best approximation to $|z|$, annihilating $\pp_m$. Doubling its positive and negative parts gives the two laws.
\end{proof}

For an even convex function the same extremal conclusion holds in every degree, since symmetrization makes consecutive degrees $2j$ and $2j+1$ equivalent. At even degree $m\ge2$ without symmetry the centre is a tip of a V-shape \cite{dlo}. The odd degree hypothesis in Corollary~\ref{convex} is essential.

\section{The two endpoints}
We use the alternation structure from \cite[Sections 2--4]{dlo}. On a curved portion the best polynomial $p$ has $m+2$ alternation points, including $-1,u,1$. The other points consist of $k$ on the left and $l$ on the right of $u$, with $k+l=m-1$. The normalised error
\[
 g_u(z)=(p(z)-F_u(z))/E_m(u)
\]
is $+1$ at $u$. Off the V-shapes the alternation points are nondecreasing with $u$ and the coefficients of the polynomial are analytic. The first derivatives of $E_m$ agree at joins with the affine pieces. At a tip there are $m+3$ alternation points. We use the numbering in the arXiv version of \cite{dlo}.

\begin{lemma}\label{ratio}
On every open curved portion write $E=E_m(u)$. Then
\begin{equation}\label{curvature}
 \frac{\dd}{\dd u}\log\frac{E+(1-u)E'}{E-(1+u)E'}
             \le-\frac{2}{1-u^2}.
\end{equation}
Both linear expressions in the ratio are positive there.
\end{lemma}
\begin{proof}\proofmark{ratio}
The case $m=1$ follows from $E_1(u)=(1-u^2)/2$. For $m\ge2$ let $\mu$ be the signed alternation measure of total variation one oriented by $g_u$. Its weights are proportional to the reciprocals of the derivatives of the nodal polynomial. This follows by comparing leading coefficients in Lagrange interpolation, and gives $\mu\perp\pp_m$. Write
\[
 L=-E\mu(\{-1\})g'_u(-1),\qquad R=E\mu(\{1\})g'_u(1),
\]
where primes on $g$ differentiate the argument. The endpoint contributions are nonnegative. Differentiating the contact equalities and summing against $\mu$ gives
\begin{equation}\label{endpoint}
       E'=L-R,\qquad E=(1+u)L+(1-u)R .
\end{equation}
Indeed at a non-endpoint the derivative of the unnormalised error at the moving contact is $\partial_u p+p'$ because $p'=F_u'$ at a smooth contact and the corner itself has velocity one. At an endpoint subtract $E g'_u$. For the second identity integrate $(p-F_u)-(z-u)(p'-F_u')$, which is a polynomial, defining the product at $u$ by continuity.

We include the endpoint comparison underlying \cite[Theorems 2.3 and 3.4]{dlo} since its use on every arc is important. For nearby parameters $u<v$ on the same arc set $G=g_u-g_v$. At the left contacts of $u$, counted outwards starting at the corner, $G$ has alternating weak signs starting positive. At the right contacts of $v$ it has alternating weak signs starting negative. The corner signs are strict for nearby parameters by the strict one-sided slopes at the corner \cite[proof of Theorem 2.3]{dlo}. The endpoints have value zero.

Moving outwards on either side, one finds a point in each successive gap between contacts at which $G'$ takes the sign $(-1)^i$, starting with $i=0$ and ending with $i=k$ on the left or $i=l$ on the right. Two equal zero values still give the required strict sign somewhere between them since the corresponding polynomial is nonconstant. Taking successive differences on each side gives $k+l=m-1$ alternating values of $G''$, the innermost on the left positive and that on the right negative when present. Away from the corners $G''$ is one polynomial of degree at most $m-2$. All its zeros are accounted for between the indicated points. Thus the outer signs of $G'$ persist to the endpoints. On the left $G''$ has outer sign $(-1)^{k-1}$ and on the right $(-1)^l$. If $k=0$ the first sign of $G''$ is negative and if $l=0$ its last sign is positive, giving the same conclusion.

It follows that $|g'_u(-1)|$ strictly decreases and $|g'_u(1)|$ strictly increases along the arc. In particular both are positive in its interior. The other factor in $L/R$ is
\[
    \frac{|\mu(\{-1\})|}{|\mu(\{1\})|}
       =\prod_{z\ {\rm interior\ contact}}\frac{1-z}{1+z}.
\]
Every factor is nonincreasing. The one at $u$ alone gives the right side of \eqref{curvature} in logarithmic derivative. Since \eqref{endpoint} gives $2L=E+(1-u)E'$ and $2R=E-(1+u)E'$, the lemma follows.
\end{proof}

The derivative of the log ratio is
$2EE''/((E+(1-u)E')(E-(1+u)E'))$. Hence $E''<0$. Matching first derivatives across the affine pieces proves concavity between tips. In odd degree the centre lies on a curved portion. Integrating \eqref{curvature} from zero gives $E'/E\le -u/(1-u^2)$ there for $u>0$, and thus $E_m(u)\le e_m\sqrt{1-u^2}$ up to the first affine piece.

\section{Deleting the endpoints}
\begin{lemma}\label{gap}
For even $N\ge2$, $e_{N-2}\ge N e_N/(N-1)$. For odd $m$ and $0<u<1/m$ one has $E_m(u)<e_m$.
\end{lemma}
\begin{proof}\proofmark{gap}
Let $p$ be the even minimax polynomial for $|z|$ in degree $N$. Use the alternating measure $\mu$ oriented by $|z|-p$ and of total variation one. We can use all $N+3$ contacts and annihilate $\pp_{N+1}$ by symmetry and alternation in $z^2$. The measure $(1-z^2)\mu$ annihilates $\pp_{N-1}$. Its pairing with the absolute value can be calculated without locating the nodes. On the support,
\[
 z(1-z^2)p'(z)=(1-z^2)|z|.
\]
The identity holds at both endpoints and the corner because the multiplier vanishes there. Since $zp'-Np$ has degree at most $N-1$,
\[
 e_N\!\int(1-z^2)\dd|\mu|
 =\int(1-z^2)(|z|-p)\dd\mu
 =\left(1-\frac1N\right)\int(1-z^2)|z|\dd\mu .
\]
Divide by the positive mass on the left and use duality for degree $N-1$, where $e_{N-1}=e_{N-2}$.

For $0<u<1/m$ the result follows from strict decrease up to the first positive tip unless a tip $v\le u$ has already occurred. At such a tip the extra contact gives $E_m(v)=E_{m+1}(v)$ by alternation. For any degree $j$ and $0\le v\le u$, the affine map taking $-1,u$ to $-1,v$ has slope $(1+v)/(1+u)$ and maps the full interval into itself. Thus $E_j(u)/(1+u)\le E_j(v)/(1+v)$. Using this twice,
\[
 E_m(u)\le(1+u)\frac{E_{m+1}(v)}{1+v}
       \le (1+u)e_{m+1}\le (1+u)\frac{m}{m+1}e_m<e_m .
\]
\end{proof}

\section{Translating the centred polynomial}
Write $m=2n+1\ge3$, $u=\sin a$, $z=\sin s$ with $0\le a\le\pi/2$, $|s|\le\pi/2$. Put
\[
 t=ma,\qquad x=ms,\qquad c=\cos a,\qquad y=\cos s,\qquad
 L=m^2(1-c),\quad V=m^2(1-y).
\]
The remaining range is $t\ge1$. Fix a number $0\le d\le m^2$ depending on $m,t$ and put
\[
 \psi(s)=|\sin s|,\quad U_\pm=\psi(s\pm a),\qquad
 P=\tfrac12(U_-+U_+),\qquad Z=\tfrac12(U_--U_+).
\]
We will approximate $(c-d/m^2)P+(1-d/m^2)y Z$ by replacing both translates by translates of the same centred minimax polynomial. The sum of the two absolute weights is $\max(|c-d/m^2|,(1-d/m^2)y)$. Thus the available error for approximating the remainder, in units of $m^{-3}$, is
\begin{equation}\label{budget}
 m e_m\, S,\qquad S=\min(L+d,\,2m^2-L-d,\,V+yd).
\end{equation}
The parameter $d$ allows a positive budget even at $s=0$.

\begin{figure}[H]\centering
\begin{tikzpicture}[x=2.9cm,y=2cm]
\begin{scope}
\draw[ax](-.1,0)--(1.78,0)node[right]{$|s|$};
\draw[ax](0,-.05)--(0,1.18);
\draw[sea,thick,domain=0:1.57,samples=81] plot(\x,{.93*cos(\x r)});
\draw[rust,thick](0,.68)--(1.57,.68);
\draw[navy,densely dashed](0,1)--(1.57,1);
\draw[navy,<->](1.18,.68)--(1.18,1);
\node[navy,anchor=west]at(1.24,.87){$S/m^2$};
\node[sea]at(.68,.21){$(1-d/m^2)y$};
\node[rust,anchor=west]at(.05,.52){$|c-d/m^2|$};
\end{scope}
\begin{scope}[shift={(2.35,0)}]
\draw[ax](-.1,0)--(1.78,0)node[right]{$t$};
\draw[ax](0,-.05)--(0,1.18)node[above]{$|x|$};
\fill[ice](.25,0)--(.25,1)--(.55,1)--(.55,.70)--(1.32,.70)--(1.32,0)--cycle;
\draw[navy,thick](.25,0)--(.25,1)--(.55,1)--(.55,.70)--(1.32,.70)--(1.32,0);
\draw[sea,thick](.25,.0125)--(.55,.05)--(1.32,.35);
\node[sea]at(.83,.47){$|x|=t$};
\node[navy]at(1.13,1.18){summation by parts};
\node[left]at(0,.70){$56$};
\node[left]at(0,1){$80$};
\node[below]at(.55,0){$4$};
\node[below]at(.25,0){$1$};
\node[below]at(1.32,0){$28$};
\node[navy,rotate=90]at(1.53,.6){tail bound};
\end{scope}
\end{tikzpicture}
\caption{Left, the larger weight determines the budget below one. Right, only the shaded region needs a finite comparison. The horizontal coordinate is schematic. In the computation the two lines $x=\pm t$ run along mesh diagonals.}
\end{figure}

We use four real functions of $v$ defined by absolutely convergent series. A sum with subscript $e$ is over even $j>m$ and one with subscript $o$ over odd $j>m$. Write $\theta=jv/m$ within a sum.
\begin{equation}\label{kernels}
\begin{aligned}
 C(v)&=-\frac{4m}{\pi}\sum_e\frac{\cos\theta}{j^2-1},
 & J(v)&=-\frac{4m^2}{\pi}\sum_e\frac{\sin\theta}{j(j^2-1)},\\
 B(v)&=-\frac{4m^3}{\pi}\sum_o\frac{\cos\theta}{(j^2-1)(j^2-4)},
 & D(v)&=-\frac{4m^2}{\pi}\sum_o\frac{(j^2+2)\sin\theta}{j(j^2-1)(j^2-4)}.
\end{aligned}
\end{equation}
For each kernel use subscripts $\pm$ for evaluation at $x\pm t$. Set
\begin{equation}\label{remainder}
\begin{aligned}
 \RR &=\tfrac12 m u(J_+-J_-+D_++D_-)-\tfrac32c(B_--B_+),\\
 W &=\tfrac12\big((1+y)C_-+(1-y)C_+\big),\\
 T &=\RR+d W+A_0\cos((1-1/m)x)+B_0\sin x.
\end{aligned}
\end{equation}

\begin{lemma}\label{transfer}
If some real $A_0,B_0$ and $0\le d\le m^2$ satisfy $|T|<m e_m S$ for all $|x|\le m\pi/2$, then $E_m(u)<e_m$.
\end{lemma}
\begin{proof}\proofmark{transfer}
A trigonometric polynomial with only even cosine and odd sine harmonics through order $m$ is a polynomial of degree at most $m$ in $\sin s$. All the functions under consideration have this symmetry. In particular the even centred polynomial yields a sum of even cosines through $m-1$. After translation, the difference of its two copies is a sum of even sine harmonics. Multiplication by $\cos s$ gives odd sine harmonics through $m$. Thus the approximation described above \eqref{budget} is admissible.

Modulo the indicated polynomial space, $m(P+yZ)=W$ since $C$ is the scaled tail of the cosine series of $\psi$ after degree $m-1$. Also
\begin{equation}\label{fourier}
               m^3(F_u(\sin s)-c P-yZ)=\RR
        \quad\bmod\pp_m(\sin s).
\end{equation}
To verify this equality divide all Fourier coefficients in the next calculation by $-4/\pi$. For $j>m$ the coefficients of $F_u(\sin s)$, obtained by splitting the integral at $s=a$, are
\[
 \frac{c\cos(ja)+u\sin(ja)/j}{j^2-1}\quad(j\text{ even}),\qquad
 \frac{c\sin(ja)-u\cos(ja)/j}{j^2-1}\quad(j\text{ odd}).
\]
The coefficients of $cP$ on even harmonics are $c\cos(ja)/(j^2-1)$. For $yZ$ on odd harmonics averaging the neighbouring even coefficients gives
$(c\sin(ja)-2u\cos(ja)/j)/(j^2-4)$. Subtracting and applying the addition formulas gives \eqref{fourier}. The last two terms of $T$ adjust only admissible harmonics. We may absorb the polynomial part of the remainder into the approximant. Its residual is bounded pointwise by $e_m(1-S/m^2)+|T|/m^3<e_m$, giving the assertion by compactness.
\end{proof}

\section{Bounds outside the rectangles}
For $m=3,5,7$ let $b_m=0.375,0.32,0.30$, respectively, and take $b_m=0.245$ for $m\ge9$. We first justify $m e_m\ge b_m$ without any computation of a minimax polynomial. For the first three cases take the positive half-interval nodes
\[
 (0,1/2,1),\quad (0,1/4,2/3,1),\quad (0,1/5,1/2,5/6,1).
\]
Weights $w_i=1/\prod_{j\ne i}(z_i^2-z_j^2)$ annihilate the powers of $z^2$ up to $n$. Thus $m|\sum w_i z_i|/\sum |w_i|$ gives $3/8,\allowbreak 115/356,\allowbreak 76370/245489$.

For $m\ge9$ let $S_n(s)=2/\pi-(4/\pi)\sum_{j=1}^n\cos(2js)/(4j^2-1)$. Test the scaled signed error
\[
             m(S_n(s)-\sin s)-0.39\cos((m-1)s)
                \qquad(0\le s\le\pi/2).
\]
At zero this is $2/\pi-0.39>0.245$. At $1/m$ it is below $-0.245$, since $m S_n(1/m)\le3/\pi$ by $1-\cos v\le v^2/2$ and telescoping, $m\sin(1/m)\ge1-1/(6m^2)$ and $\cos(1-1/m)>0.54$. At $s=j\pi/(m-1)$, $1\le j\le n$, use
\[
 m(S_n-\sin s)=-\frac{2m}{\pi(m+2)}
                \frac{\sin(ms)}{m\sin s}+R,\qquad
 |R|\le\frac{1.28}{(m\sin s)^2}.
\]
Indeed $m(S_n-\sin s)$ is the real part of
\[
  \frac{2m}{\pi}\int_0^1
       \frac{v^{m-1}(1-v^2)e^{\mathrm i(m+1)s}}{1-v^2 e^{2\mathrm i s}}\dd v .
\]
Replacing the denominator by $1-e^{2\mathrm i s}$ gives the main term. The error is bounded by
$m\int_0^1 v^{m-2}(1-v^2)^2\dd v/(2\pi\sin^2 s)$ using $|1-v^2e^{2\mathrm i s}|\ge2v\sin s$. Integration gives the stated bound. At our nodes $\sin(ms)=(-1)^j\sin s$ and $m\sin s\ge\pi$ by $\sin v\ge v-v^3/6$ at $v=\pi/(m-1)$. Since $1.28/\pi^2<0.145$, there are $n+2$ alternating errors of modulus greater than $0.245$. The difference with a closer approximant, symmetrised and written as a polynomial of degree $n$ in $\sin^2 s$, would have too many zeros.

\begin{lemma}\label{rectangle}
For $1\le t\le m\pi/2$, parameters in Lemma~\ref{transfer} can be chosen so that on the whole interval
\[
               b_m S-|T|\ge\max(3,t^2)/300 .
\]
\end{lemma}
\begin{proof}\proofmark{rectangle}
We give the estimates outside two bounded rectangles here and verify the interiors in the next two sections. For any of the four kernels $K$ we use
\begin{equation}\label{far}
 |K(v)|\le \frac{4}{\pi m|\sin(v/m)|}.
\end{equation}
Indeed summation by parts costs the first coefficient times $1/|\sin(v/m)|$ because the magnitudes decrease and the phases advance by $2v/m$. The magnitude of the first coefficient is at most $4/(\pi m)$, using $j=m+1$ for the even sums and $j=m+2$ for the odd sums. In the last series use $j^2-4\ge m^2$ and $(j^2+2)/(j^2-1)\le j/m$. Also $|C|\le 2/\pi$ by telescoping.

\paragraph{Large $t$.}
For $t\ge28$ we have $m\ge19$. Take $A_0=B_0=0$ and $d=0.15L$. Here $|J|,|D|\le0.34$ and $|B|\le0.23$. Indeed relative to the leading reciprocal powers $j^{-3},j^{-3},j^{-4}$ in their summands, the rational corrections are at most $1+8/m^2$. Bound the sums of the powers by integrating over the midpoint cells of length two, starting at $m$ or $m+1$. It follows that
$|\RR|\le0.68t+0.69$ and $|W|\le0.64$. We use $L\ge (4/\pi^2)t^2>0.405t^2$.

For $|x|\ge ht$ with $0\le h\le0.8$ one has $V\ge h^2 L$ by concavity of sine. Thus $S\ge(0.15+0.85h^2)L$ by \eqref{budget}, using $V+yd=d+(1-d/m^2)V$ and $2m^2-L-d\ge0.85L$. For $h=0.8$ the surplus divided by $t^2$ is at least
\[
 0.405(0.245\cdot0.694-0.64\cdot0.15)-0.68/28-0.69/28^2>0.004.
\]
On $ht\le |x|\le\lambda t$ with $\lambda<1$, both $m|\sin((x\pm t)/m)|$ are at least $2(1-\lambda)t/\pi$, since $t\le m\pi/2$. By \eqref{far}, $|T|\le 2(2t+3+0.15L)/((1-\lambda)t)$. Take $h=j/20$, $\lambda=(j+1)/20$ for $0\le j\le15$. The coefficient of $L$ in the resulting lower bound is positive. Thus $(b_m S-|T|)/t^2$ is at least
\[
 0.405\cdot0.245(0.15+0.85h^2)-
 \frac{2}{(1-\lambda)t}\left(\frac2t+\frac{3}{t^2}+0.405\cdot0.15\right).
\]
Each bound increases with $t$. At $28$ all sixteen rational values exceed $0.004$, by substitution (the least occurs at $j=2$).

\paragraph{Large $|x|$.}
Use $X=80$ on $1\le t\le4$ and $X=56$ on $4\le t\le28$, treating the two closed strips separately. If $|x|\ge X$ then $m\ge37$. Use the parameters of the corresponding strip below. Here $d\le79$, $S=L+d$ since $V\ge0.405\cdot56^2$ and $L\le392$, and $L\ge0.475t^2$ by $t/m\le28/37$ and the fourth order Taylor bound. Thus \eqref{far} gives the sufficient condition
\begin{equation}\label{outer}
 \frac{2(2t+3+d)}{X-t}+|A_0|+|B_0|
                 +\frac{\max(3,t^2)}{300}<0.245(0.475t^2+d).
\end{equation}
Indeed $m|\sin((x\pm t)/m)|\ge2(X-t)/\pi$. We check \eqref{outer} together with the rectangles.

\section{A finite comparison for every degree}

The two rectangles $|x|\le X$ on the strips above are intersected with $t,|x|\le m\pi/2$. For $1\le t\le10$ take the triples $(A_0,B_0,d)$ from Table~\ref{params} below. Each row works on its closed interval of length $1/4$. Either neighbouring choice works at a join. On $10\le t\le28$ take $(0,0,t^2/10)$. The coefficients were selected by linear programming. Their verification consists of strict inequalities at specified points and the estimates that follow.

Use mesh size $h=1/40$ in both coordinates. Round $m\pi/2$ up to the next mesh point when it cuts a cell, continuing the kernel formulas below to that mesh point. For every odd $3\le m\le M=1001$ test all mesh points using the indicated constants on each strip. At such a point set
\[
 H=43+10t+7d+|A_0|+|B_0|+2th.
\]
The inequalities checked are
\begin{equation}\label{check}
 b_m S-|T|>\frac{\max(3,t^2)}{300}+0.002+\tfrac12 H h^2+\one_{\{m=M\}}\Delta,\qquad
\end{equation}
where
\[
 \Delta=0.0065t+0.0069d+0.080|A_0|+0.01+
           \frac{t^4/24+d t^2/2}{10^6}.
\]
The term $\Delta$ compares the last mesh with every higher degree. The numerical reserves and the grid counts are given in Section~\ref{sec:arithmetic}.

\paragraph{Kernel evaluation.}
For $0\le w=v/m\le\pi$ start with the following functions and remove their harmonics of order at most $m$:
\begin{align*}
 &\sin w,\qquad H_2(w)=\tfrac12\sin(2w),\qquad
 H_1(w)=(1-2w/\pi)\sin w-\cos w/\pi .
\end{align*}
For $\sin w$ and $H_i$ respectively remove the sums
\[
  \frac2\pi-\frac4\pi\sum_{\substack{1\le j\le m\\ j\ {\rm even}}}
  \frac{\cos(jw)}{j^2-1},\qquad
  -\frac4\pi\sum_{\substack{1\le j\le m\\ j\ {\rm odd},\,j\ne i}}
  \frac{\cos(jw)}{j^2-i^2}.
\]
These are the respective cosine series by integration. In particular the frequency one coefficient of $H_1$ vanishes. Denote the three remainders by $P_0,P_2,P_1$ and their integrals from zero by $I_0,I_2,I_1$. Before subtracting the low frequencies the three integrals are
\[
 1-\cos w,\qquad \tfrac12\sin^2 w,\qquad
 1-(1-2w/\pi)\cos w-(3/\pi)\sin w .
\]
Then
\begin{equation}\label{low}
 C=m P_0,\quad J=m^2 I_0,\quad B=m^3(P_2-P_1)/3,\quad
 D=m^2(2I_2-I_1).
\end{equation}
Use parity for $v<0$. When $|v|$ exceeds $m\pi$ at a rounded mesh point, use the same finite formulas on the positive side out to $m\pi+2h$. No periodic continuation is used there.

\paragraph{Interpolation inside a cell.}
On either side of zero all four kernels have bounds $1,3,4$ on their absolute values and first and second derivatives in $v$, including the indicated extension. Here are details. Set $C_2=m P_2$. On the unextended interval $|C|,|C_2|\le 2/\pi$ by telescoping. The finite formulas give $|C''|\le1$ and $|C_2''|\le2$ also on the extension by summing $j^2/|j^2-i^2|$ over the removed frequencies. For example the odd sum for $i=2$ is at most $1/3+(m-1)/2+4/3$ using $\sum_{j\ge3,\ j\ {\rm odd}}1/(j^2-4)=1/3$. Taking a unit step toward the longer side gives $|C'|,|C_2'|\le 1.28+1$ before extension. The extra distance is at most $0.05$.

In \eqref{kernels}, comparison of the summands with those for $C$ and $C_2$ gives $|J|,|B|,|B'|\le0.64$ before extension, and $|D|\le 0.64(1+3/24)$. The identities
\[
 J'=C,\qquad B''=-C_2-B/m^2,\qquad D'=C_2+3B/m^2
\]
follow from \eqref{low}. They propagate the bounds over the extra $0.05$. For instance up to a first value $|B|=1$ we would have $|B''|\le1+1/9$ and hence $|B|<0.68$ throughout that distance. They also give the claimed derivative bounds, including $|D''|\le |C_2'|+3|B'|/m^2$.

Triangulate each mesh square along a diagonal containing $x=t$ or $x=-t$ whenever one crosses it. On each closed triangle all functions are smooth from its interior. For either sign of $T$ subtract $b_m$ times any one of the three expressions in \eqref{budget}. Add either $3/300$ or $t^2/300$ to this difference. Every entry of its Hessian is bounded by $H$ evaluated at any vertex of the triangle. Indeed the two parts of $\RR$ cost at most
\[
 2(4t+6+1/m)+3(4+6/m+1/m^2).
\]
The first and second partials of $W$ are bounded by $3+1/m$ and $4+6/m+1/m^2$, and $|W|\le1.02$ even on the extension. For the variable choice of $d$ one pays in addition at most $1.4t+0.21$. The three expressions multiplied by $b_m$ cost less than one in second derivatives since $d\le m^2$. These bounds leave room to replace $t$ by $t+h$ and $d$ by $d+0.2th+0.1h^2$ in the variable case.

The linear interpolant on that triangle has error at most $Hh^2/2$. In fact if a random vertex has the barycentric probabilities of the point, the expected squared sum of the absolute coordinate displacements is at most $h^2$ by the two variance bounds $h^2/4$. Apply Taylor's formula and average. The same interpolation in one variable verifies \eqref{outer} between mesh points since for each choice in the maximum the difference there has second derivative of modulus below one.

\paragraph{All $m\ge M$.}
In each series \eqref{kernels} put $w=j/m$. The series is $-2/\pi$ times a midpoint sum of mesh $2/m$ for $w^{-p}$ times the corresponding sine or cosine of $wv$, up to relative changes of the positive weights at most $8/m^2$. Here $p=2,3,4,3$ for $C,J,B,D$. The cells start at $1$ for the even sums and $1+1/m$ for the odd ones. The error against the integral from $1$ to infinity is at most
\[
 0.64\left[\frac{\one_{\rm odd}}m+
      \frac{8+p/2+|v|+v^2/(2(p-1))}{m^2}\right].
\]
Indeed for a cell of width $2/m$ the midpoint remainder is bounded by $1/(2m^2)$ times the integral of the absolute second derivative. Integrate the three terms obtained by differentiating the product twice. The unmodified positive weight sum is at most one by convexity.

For $|v|\le84$ add the two remainders at $M$ and any larger odd $m$. The changes in $C,J,B,D$ are at most $0.0048$, $0.0025$, $0.003$ and $0.0038$ respectively. Since the change in $m\sin(t/m)$ is at most $t^3/(6M^2)$ and that in either cosine is at most its squared scaled argument divided by $2M^2$, the changes in $\RR,W$ are at most
\[
              0.0065t+0.01,\qquad 0.0069 .
\]
For $W$ use $0.0048+0.64\cdot80^2/(2M^2)<0.0069$. The first uses $0.0063t+0.009$ from the four kernels, plus $1.28t^3/(6M^2)+1.92t^2/(2M^2)$. The cosine multiplying $A_0$ in \eqref{remainder} changes by at most $80/M$. Finally $S$ lies between $d+\min(t^2,x^2)/2$ and that value minus $(t^4/24+d t^2/2)/M^2$. To see this, $2m^2-L-d$ is inactive and $V+yd=d+(1-d/m^2)V$ increases in $|x|$, so the lower bound need only use $|x|$ up to $t$. These comparisons give $\Delta$. Apply the interpolation estimate at the new degree.

\section{Verification of the integer certificate}\label{sec:arithmetic}
The accompanying \texttt{shift\_check.cpp} reads the triples in \texttt{shift\_rows.h}. The table below gives the same integers so the check can also be made from the paper alone. We describe both the finite loop and the precision needed to reproduce it.

\begin{enumerate}
\item For each odd $m=3,\ldots,1001$ and each of the two strips $[t_0,t_1]$ put $b=\min(40X,\lceil20\pi m\rceil)$ and $a_*=\min(40t_1,b)$. Tabulate \eqref{low} for $v=j/40$, $0\le j\le b+a_*$. These tables may be shared.
\item For each parameter row in this strip meeting the unrounded range in positive length take every grid index $i$ in its closed interval, up to $a_*$. Include the last strip $400\le i\le a_*$ for the variable coefficients. For $t=i/40$ and $x=j/40$, $-b\le j\le b$, check \eqref{check}. At a strip boundary test both choices when both strips occur.
\item Check \eqref{outer} for the last group of rows and $10\le t\le28$ at all the grid values of $t$, with spare margin $0.004$.
\end{enumerate}

The loop tests $2\,580\,785\,804$ point and parameter combinations. After subtracting the right side of \eqref{check}, the least computed surplus in units of $10^{-7}$ is $116054$, at $m=1001,\ x=-42/40,\ t=76/40$. The comparison \eqref{outer} passes with the stated reserve. The code uses integer arithmetic throughout. The following bounds suffice to check truncations.

\paragraph{Kernel precision.}
Use scale $U=2^{61}$ with $733972625820500306/U$ for $1/\pi$, within $1/U$ by the alternating series for $\pi/4=4\arctan(1/5)-\arctan(1/239)$ with 24 terms. Round arguments down at scale $U$. The mesh caps can be checked with the same enclosure. For arguments of modulus at most $3.2$, use the sine and cosine series through order 60, updating the magnitude of term $k$ by multiplying by the argument and dividing by $k$. Each division costs less than $1/U$. A term has propagated error at most $e^{3.2}/U$, since products of $r$ successive multipliers are bounded by $3.2^r/r!$. The omitted tails are below $1/U$. Thus either coordinate has error below $800/U$ including the argument error.

Generate multiples by complex multiplication with these rounded coordinates, truncating the real products at scale $U$. At harmonic $j$ the coordinate error is at most $1300j/U$, by summing the perturbations of a unit rotation with per-step norm error at most $1200/U$ for $j\le1001$. In each of the six sums in \eqref{low} before scaling, the sum of the absolute coefficients times their harmonic numbers is less than 16, by summation of the displayed rational bounds up to $1001$. Each coefficient has error below $4/U$ and each product adds at most $1/U$. The elementary terms outside the sums cost less than $10000/U$. Thus each unscaled sum has error below $40000/U$.

\paragraph{Comparison precision.}
Convert the kernels and the elementary factors in \eqref{remainder} to scale $10^7$, truncating. From \eqref{low} the error in $B$ is less than $0.000012$, and each other kernel has error below $0.0000002$. The same latter bound holds for $c,y,m u,L,V$ and the two harmonics. Using $d\le79$, $t\le28$, $|A_0|+|B_0|<5$ and the kernel bounds gives errors below $0.00006$ in $\RR$ and $0.000001$ in $W$. For instance the $B$ terms in $\RR$ cost at most $3(0.000012+0.0000002)$ before the final division is rounded. The minimum in $S$ changes by at most the largest of the changes in its three arguments, below $0.000017$. Thus the total error in the point comparison is below $0.001$, including the computation of the reserves and division at scale $10^7$. The variable $d=t^2/10$ is representable on the mesh. All scaled products in the first calculation fit signed 128-bit integers and the point comparisons fit signed 64-bit integers. The check was also run with signed overflow detection. Thus the $0.002$ reserve covers the arithmetic errors. This completes the proof of Lemma~\ref{rectangle}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{conjecture}]\proofmark{conjecture}
Lemma~\ref{ratio} and the joining argument give the first assertion. For odd $m$ use symmetry and take $u>0$. The case $m=1$ follows from its formula. Suppose $m\ge3$. For $u\ge u_0=\sin(1/m)$ we have $t\ge1$. Keeping the surplus in the proof of Lemma~\ref{transfer} gives
\[
   e_m-E_m(u)\ge\frac{\max(3,t^2)}{300m^3}\ge\frac{u^2}{300m}.
\]
The centred partial sum $S_n$ gives $m e_m\le2/\pi$ by summing its tail, so this suffices.

For $0<u<u_0$ at or beyond the first positive tip, the proof of Lemma~\ref{gap} gives
\[
 e_m-E_m(u)\ge\tfrac34 e_m(u_0-u).
\]
Dilation fixing $1$ gives $E_m(u)\le E_m(u_0)(1-u)/(1-u_0)$. Hence the same deficit is at least $1/(100m^3)-(3/2)e_m(u_0-u)$. Twice the first lower bound plus the second gives, on dividing by three, $1/(300m^3)\ge u^2/(300m)$.
On the central curved portion we already have the stronger bound $e_m\sqrt{1-u^2}$. On the intervening affine piece use the bounds at its two ends and concavity of $e_m(1-u^2/200)$.
\end{proof}

\section{All extremal functions and laws}\label{sec:extreme}
Let $M_m=\max_{|u|\le1}E_m(u)$. In particular $M_m=e_m$ in odd degree. By Theorem~\ref{conjecture} there is one local maximum between each consecutive pair of tips, with the endpoints of the interval counted as boundaries. Indeed the affine slopes are nonzero and the intervening curved portion is strictly concave. On the two outer intervals use also $E_m(\pm1)=0$. Thus there are only $m$ candidates for $M_m$. For even $m\ge2$,
\[
                 e_m<M_m<e_{m-1}.
\]
The first inequality holds because zero is a tip. For the second, equality would require a maximizing shift also to maximize the error at degree $m-1$, hence to vanish.

\begin{theorem}\label{extreme}
For $m\ge1$ let $f$ be continuous on $[-1,1]$ and suppose its distributional second derivative on $(-1,1)$ is a signed measure of total variation at most two. Then $\dist_\infty(f,\pp_m)\le M_m$. Equality holds precisely for
\[
                   f(z)=a+bz\pm |z-u|,\qquad E_m(u)=M_m .
\]
For each such $f$ precisely one unordered pair of probability laws matching moments through $m$ has expectation gap $2M_m$. Together the laws have $m+2$ atoms, including both endpoints and $u$.
\end{theorem}
\begin{proof}\proofmark{extreme}
Write $\nu=f''/2$. Subtracting $\int F_u\dd\nu(u)$ leaves an affine function. The bound follows. In case of equality choose an alternating measure $\mu$ on $m+2$ points of total variation one annihilating $\pp_m$ with $\int f\dd\mu=M_m$. Then $\|\nu\|=1$, and
\[
             \left|\int F_u\dd\mu\right|=E_m(u)=M_m
             \qquad\text{for }|\nu|\text{-almost every }u .
\]
Every such $u$ belongs to the support of $\mu$. Otherwise the integral is affine around $u$, so the finite set of maximizing shifts would contain an interval. Both endpoints belong to the support as well, since expanding a shorter support interval to $[-1,1]$ and moving $u$ with it would increase the integral in modulus while preserving annihilation and total variation.

Suppose two different shifts $u,v$ give equality. Subtract the two minimax errors, reversing one sign if necessary so that they agree on all $m+2$ atoms. The difference vanishes at the atoms, so its derivative has a zero in each of the $m+1$ gaps. It has another $m-2$ zeros at the common smooth interior contacts. Between successive derivative zeros on each of the three pieces cut out by $u,v$ lies a zero of the same polynomial of degree at most $m-2$, the second derivative off the corners. For $m\ge3$ this gives at least $2m-4>m-2$ zeros. The difference would be piecewise affine and vanish on all three pieces, which contradicts its slope jumps.

For $m=1$ the maximizing shift is unique. For $m=2$ the two candidates are $\pm a$ by symmetry. On $-1,-a,a,1$ the normalized alternating weights give $|\int F_a\dd\mu|=a(1-a)/(1+a)\le3-2\sqrt2$. Yet on $-1,-1/4,1/2,1$ the same calculation for $F_{1/2}$ gives $9/50>3-2\sqrt2$. Thus $\nu$ is a signed unit point mass in every degree.

Finally the minimax error for a maximizing corner has only the indicated $m+2$ contacts. For $m\ge2$ there are at most $m$ smooth interior stationary points, since between successive ones on each side lies a zero of $p''$. Here $p$ cannot be affine, as an affine error on each side of a single corner cannot alternate at $m+2$ points. An extra contact would use all $m$ stationary points, leaving none in the gaps, hence would give $m+3$ alternating contacts. Dropping an endpoint would contradict the support argument above. For $m=1$ the three contacts are immediate. Any pair attaining the gap has half-difference of total variation one supported on the contacts, so interpolation determines it up to sign. Its two parts determine the laws.
\end{proof}

\section{Which peak wins in even degree?}
We now compare the $m$ candidates directly. Let $\beta$ denote Bernstein's constant $\lim_{n\to\infty}2n e_{2n}$.

\begin{theorem}\label{winner}
For every even $m\ge2$ the only global maxima are the two peaks adjacent to the tip at zero. Writing $u_m$ for the positive maximizer, we have
\[
           0<u_m<4/m,\qquad
           M_m=\frac{\beta}{m-1}+O(m^{-3}).
\]
For $m\ge64$ the error in the second formula is at most $1/m^3$. Hence among convex $1$-Lipschitz functions the only extremizers up to constants are $F_{u_m}$ and $F_{-u_m}$.
\end{theorem}

The scale of the comparison matters. Near zero the cost of missing a peak can be of order $m^{-2}$, while consecutive peak heights can be much closer. We will compare only two values of the error curve before bounding its far end. The comparison uses a periodic function with a single corner,
\[
        H(s)=2|\sin(s/2)|,\qquad A_n=2e_{2n}.
\]
Indeed $A_n$ is its best uniform trigonometric error of degree $n$. Symmetrize and use $\cos s=1-2\sin^2(s/2)$.

\begin{figure}[H]\centering
\begin{tikzpicture}[x=1.57cm,y=1cm]
\fill[ice] (4,0) rectangle (7.2,3.14);
\draw[ax](-.1,0)--(7.45,0) node[right]{$mu$};
\draw[navy!55,dashed](0,2.62)--(7.2,2.62);
\node[navy,above]at(.52,2.62){$E_m(x)$};
\draw[sea,very thick] (0,.88)--(.34,1.45) .. controls (1.1,3.06) and (1.95,2.98) .. (2.72,1.32)--(3.05,.67)--(3.44,1.33) .. controls (4.26,2.72) and (5.12,2.55) .. (5.83,1.08)--(6.16,.43)--(6.49,.94)..controls (6.8,1.47) and (7.04,1.68)..(7.2,1.74);
\draw[rust,thick] (3.14,.82)--(4.14,2.62);
\draw[navy,densely dashed] (1.57,0)--(1.57,2.62);
\draw[rust,densely dashed] (3.14,0)--(3.14,.82);
\fill[navy](1.57,2.62) circle(1.9pt);
\fill[rust](3.14,.82)circle(1.9pt);
\draw[navy,thin](4,0)--(4,3.14);
\draw[rust,<-](3.63,1.7)--(4.72,3.25)node[anchor=west]{affine upper bound};
\node[navy,below] at(0,0){$0$};
\node[navy,below] at(1.57,0){$mx$};
\node[rust,below] at(3.14,0){$mz$};
\node[navy,below] at(4,0){$4$};
\node[navy] at(5.33,.38){Fourier estimate};
\end{tikzpicture}
\caption{The two comparisons, schematically. A later peak as high as the test value at $x$ would have to lie to the right of $z$. Extending the affine bound from $z$ then forces it into the shaded region.}
\end{figure}

\begin{lemma}\label{barriers}
Suppose $m\ge4$ is even. Take $0<x<z<1$, $L\le E_m(x)$, $J\ge E_m(z)$, $U\ge e_m$, $B\le e_{m-2}$, all positive. It suffices for the location claim that
\begin{align}
 L&>\max(U,J),\qquad \frac{U(1+x)}{L}<\frac{2B}{B+U},\label{firstside}\\
 2L/U-2+x&>z,\qquad (1+z)L/J-1\ge4/m,\label{secondside}
\end{align}
and that $E_m(u)<L$ for $4/m\le u\le1$.
\end{lemma}
\begin{proof}\proofmark{barriers}
For $s<t$ in $(-1,1)$ the affine changes of interval used in Lemma~\ref{gap} give
\[
        \frac{1-t}{1-s}\le \frac{E_j(t)}{E_j(s)}
                  \le\frac{1+t}{1+s}.
\]
Let $v$ be the first positive tip in degree $m$. There is a tip $w$ of degree $m-1$ in $(0,v)$ by \cite[Lemma 4.8 and proof of Theorem 4.9]{dlo}. At any tip the error equals that of the next degree. Thus
\[
 (1-w)B\le E_{m-1}(w)=E_m(w)\le (1+w)U,
 \qquad E_m(v)=E_{m+1}(v)\le e_m
\]
by Theorem~\ref{conjecture} and parity. If $v\le x$, then
$2B/(B+U)\le1+w<1+v\le U(1+x)/L$, a contradiction.

Since $x<v$, we have $v\ge1-(1-x)U/L$. Any $u\ge v$ with $E_m(u)\ge L$ would satisfy
\[
      u\ge(1+v)L/U-1\ge2L/U-2+x>z .
\]
Now apply the affine comparison from $z$ to obtain $u\ge(1+z)L/J-1$. This is impossible by the last hypothesis. The same hypothesis bounds the winning location.
\end{proof}

\section{One corner on the circle}
For $u=\sin a\in[0,1]$ put $c=\cos a$, $0\le a\le\pi/2$, and $\alpha=2c/(1+c)$. Thus $1-\alpha=u^2/(1+c)^2\ge u^2/4$.

\begin{lemma}\label{twocorners}
For even $m\ge8$ one has
\begin{equation}\label{circlebound}
 m^3 E_m(u)\le \alpha m^3 A_{m-1}+
 b_m^*+0.67\,mu(1-\alpha)+0.56\,u/m ,
\end{equation}
where $b_m^*=0.35$ for $m<64$ and $0.32$ otherwise. If $\sin(ma)=0$ one may substitute $A_m$ for $A_{m-1}$.
\end{lemma}
\begin{proof}\proofmark{twocorners}
On writing the variable as $\sin s$ we have two corners at $a$ and $\pi-a$. Give each a nonnegative weight which is small at the other corner. The factor $\alpha$ makes both first derivative jumps correct. Put
\[
 H_1=H(s-a),\quad H_2=H(s+a-\pi),\qquad
 G(s)=\tfrac\alpha2\big((1+\cos s)H_1+(1-\cos s)H_2\big).
\]
Replacing both copies of $H$ by the same even trigonometric approximant of degree $m-1$ costs at most $\alpha A_{m-1}$. The result is invariant under $s\mapsto\pi-s$, so is a polynomial of degree at most $m$ in $\sin s$. With degree $m$ in the two copies the only forbidden harmonic comes from $\cos s$ times the difference of the top harmonics. This difference vanishes if $\sin(ma)=0$.

It remains to approximate $|\sin s-u|-G(s)$. Write $D_j=(j^2-1/4)(j^2-9/4)$. In the Fourier convention of Section 4, with the factor $-4/\pi$ removed, the coefficient at $j>m$ is
\[
 \begin{cases}
  R_j\cos(ja)+S_j\sin(ja),&j\text{ even (cosine)},\\
  R_j\sin(ja)-S_j\cos(ja),&j\text{ odd (sine)},
 \end{cases}
\]
where
\[
 R_j=\frac{c}{j^2-1/4}\left(\frac{3/4}{j^2-1}
                         -\frac{3\alpha/2}{j^2-9/4}\right),\qquad
 S_j=u\left(\frac1{j(j^2-1)}-\frac{\alpha j}{D_j}\right).
\]
Indeed $H$ has cosine coefficient $-2/(\pi(j^2-1/4))$ by integration. The half sum and half difference of the neighbouring reciprocal denominators are $(j^2+3/4)/D_j$ and $2j/D_j$. Subtract from the two coefficients of $|\sin s-u|$ computed in Lemma~\ref{transfer}.

For clarity, setting $r=(m+1)^{-2}$ gives
\[
 |R_j|\le\frac{3j^{-4}}{4(1-r/4)}
 \left(\frac2{1-9r/4}-\frac1{1-r}\right),\quad
 |S_j|\le\frac{u}{1-r}\left((1-\alpha)j^{-3}
           +\frac{3j^{-5}/2}{(1-r/4)(1-9r/4)}\right).
\]
For the first bound take the larger endpoint in $\alpha$ and expand the difference in powers of $1/j^2$. For the second use $j^2(j^2-1)-D_j=3j^2/2-9/16$. Sum absolutely using $\sum_{j>m}j^{-p}\le m^{1-p}/(p-1)$, and multiply by $4/\pi$. The retained harmonics form an admissible polynomial, giving \eqref{circlebound}.
\end{proof}

\subsection{A divided difference at the opposite corner}
The lower bound has to account for the second corner even though it is almost a half turn away. Its contribution is controlled by the last mass of the extremal measure for the first.

\begin{lemma}\label{fold}
For even $m\ge8$,
\begin{align}
 e_m&\ge A_m-\frac{\tan(\pi/(2m))}{4m^2},\label{centerfold}\\
 E_m(\sin a)&\ge(\cos a)A_{m-1}-
         \frac{2\sin a-a\cos a}{4(m-1)^2},
          \qquad a=\frac{\pi}{2m}.\label{testfold}
\end{align}
\end{lemma}
\begin{proof}\proofmark{fold}
For $N=m$ or $m+1$ approximate $f(t)=-\sqrt{2-2t}$ in degree $N-1$. Its error is $A=A_{N-1}$. Let $g=(f-p)/A$ for the best polynomial $p$, and write the contacts in increasing order as $x_0,\ldots,x_N$. Both endpoints occur, since $f^{(N)}>0$ on the open interval limits the number of interior stationary points to $N-1$ by Rolle's theorem. The signs are $s_i=(-1)^{N-i}$ by the positive divided difference of order $N$. Let $\nu$ have masses of these signs proportional to $1/\prod_{j\ne i}|x_i-x_j|$ and total variation one. Thus $\int f\dd\nu=A$.

\paragraph{Locating the contacts.}
With $T_j(\cos s)=\cos(js)$, we claim
\begin{equation}\label{nodes}
    -\cos(i\pi/N)\le x_i\le-\cos(i\pi/(N-1))
       \qquad(1\le i<N).
\end{equation}
If the first bound fails, take $x_0,\ldots,x_i$ followed by the nodes $-\cos(j\pi/N)$ for $i\le j\le N$. The values of $g-T_N$ alternate weakly in sign, ending nonpositive. Its divided difference of order $N+1$ would be nonpositive, whereas $f^{(N+1)}>0$. If the second bound fails, take the nodes $-\cos(j\pi/(N-1))$ for $0\le j\le i$, followed by $x_i,\ldots,x_{N-1}$. Now $g+T_{N-1}$ has nonpositive divided difference of order $N$, again impossible. The mean value theorem for divided differences only requires continuity at the right endpoint.

In fact $|g'(-1)|\ge(N-1)^2$. Take the order-$N$ divided difference of $g+T_{N-1}$ on $x_0,x_0,x_1,\ldots,x_{N-1}$. The value at $x_0$ is zero and the nonrepeated terms are nonpositive. Hence the derivative at $x_0$ has sign $(-1)^{N-1}$, opposite to $T_{N-1}'(-1)$. Integrating $(1-t)g'(t)$ against $\nu$ gives $-1/2$, since $(1-t)f'=-f/2$ and the polynomial part vanishes. The product at $1$ is defined by continuity. Only the left endpoint contributes, so
\[
                   \lambda=|\nu\{-1\}|\le 1/(4(N-1)^2).
\]

\paragraph{The two branch cuts.}
Put $D(t)=\prod_{i=0}^N(t-x_i)$ and $b=(\sum_i1/|D'(x_i)|)^{-1}$. The divided difference gives
\[
  -\int\sqrt{1-t^2}\dd\nu=R+(-1)^N S,\quad
  R=\frac b\pi\int_0^\infty\frac{\sqrt{y(2+y)}}{D(1+y)}\dd y,\quad
  S=\frac b\pi\int_0^\infty\frac{\sqrt{y(2+y)}}{|D(-1-y)|}\dd y .
\]
To see this, integrate $-\sqrt{1-t^2}/D(t)$ counterclockwise around the nodes, choosing the square root positive on $(-1,1)$. Deform to the cuts outside the interval. The upper boundary values of the numerator have imaginary parts $\sqrt{y(2+y)}$ on the right and its negative on the left. Small circles at the endpoints cost $O(\sqrt{\epsilon})$ and the outer integral vanishes. For $f$ only the right cut occurs with numerator $\sqrt{2y}$, giving $R\ge A$.

The left contribution satisfies
\[
   S=\frac{\lambda}{\pi}\int_0^\infty\frac{\sqrt{y(2+y)}}y
                \prod_{i=1}^N\frac{1+x_i}{1+x_i+y}\dd y,\qquad
 \lambda\frac{\pi}{2N}\le S\le\lambda\tan\frac{\pi}{2(N-1)}.
\]
Indeed \eqref{nodes} bounds the product below by the one for the Chebyshev nodes of order $N$ and above by that for order $N-1$, dropping the extra factor. For order $k$ substitute $y=\cosh v-1$. The product becomes
$2k\sinh v/((1+\cosh v)\sinh(kv))$ by the roots of the Chebyshev polynomial of the second kind. Thus the integral including the factor $1/\pi$ is
\[
 \frac{2k}{\pi}\int_0^\infty\frac{\sinh v}{\sinh(kv)}\dd v
             =\tan\frac{\pi}{2k},
\]
by expanding the denominator in odd exponentials and using the partial fractions of the tangent.

\paragraph{Folding the measure.}
For each $t=\cos s$, $0\le s\le\pi$, split its signed mass equally between $\sin(a+s)$ and $\sin(a-s)$. The average of a harmonic of order $j$ is a multiple of $\cos(js)$. With $N=m+1$ and $a=0$ this annihilates all polynomials of degree at most $m$ and gives \eqref{centerfold} from $R-S$.

For $N=m$ take $a=\pi/(2m)$. The last harmonic in a polynomial of $\sin s$ is a cosine since $m$ is even. Its average vanishes by $\cos(ma)=0$. The average of the two shifted absolute values is
\[
       \max\big(\cos a\sqrt{1-t^2},\ \sin a(1-t)\big).
\]
Only at $t=-1$ can the second term be strictly larger, by the lower bound on $x_1$. The negative of the integral is therefore $(\cos a)(R+S)-2\lambda\sin a$. The folded measure has total variation at most one. Duality now gives \eqref{testfold}.
\end{proof}

\section{Separating the peaks}

\begin{corollary}\label{rate}
For $n\ge4$,
\[
        |nA_n-\beta|\le0.14/n^2,\qquad 0.279<\beta<0.281 .
\]
\end{corollary}
\begin{proof}\proofmark{rate}
For even $m\ge8$ apply Lemma~\ref{twocorners} at zero with $A_m$ and use \eqref{centerfold}. This gives $|e_m-A_m|\le0.41/m^3$, since $m\tan(\pi/(2m))/4<0.41$ for $m\ge8$. In particular
\[
          |n A_n-2n A_{2n}|\le0.41/(4n^2).
\]
Iteration and Bernstein's limit \cite[p.~333]{varga} give the first bound. The rational comparisons below include $0.2799<32e_{32}<0.2801$. Use $n=16$ to obtain the second bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{winner}]\proofmark{winner}
Degree two has only the tip at zero. For even $m\ge64$ take
\[
         x=\sin\frac{\pi}{2m},\qquad z=\sin\frac{\pi}{m},
      \qquad L=A_{m-1}-0.77/m^3 .
\]
By Corollary~\ref{rate}, $0.279<mA_{m-1}<0.286$. In \eqref{testfold} the two costs in units of $m^{-3}$ are at most
\[
       0.286\,\pi^2/8,\qquad
       \frac{\pi}{8}(64/63)^2(1+\pi^2/(8\cdot64^2)),
\]
with sum below $0.77$. Hence $E_m(x)\ge L$. At $z$ the improved bound of Lemma~\ref{twocorners} applies, giving $J=A_m+0.33/m^3$. Indeed the term with $1-\alpha$ is absorbed by $m^3 A_m(1-\alpha)$.

Use $U=e_m$, $B=e_{m-2}$. The bounds of Corollary~\ref{rate} give
\[
 mL\ge\beta(1+1/m)-0.92/m^2,\quad
 m\max(U,J)\le\beta+0.56/m^2,\quad
 (m-2)B\ge\beta-0.56/(m-2)^2.
\]
Consequently $L/\max(U,J)>1+0.90/m$ and $(B-U)/(B+U)>0.90/m$. For the latter, $B/U\ge m(1-4.3/m^2)/(m-2)$. With $1.57<mx<1.571$ and $3.14<mz<3.142$, these imply both inequalities in \eqref{firstside} and \eqref{secondside}.

For $u\ge4/m$ the gain in \eqref{circlebound} relative to $m^3 A_{m-1}$ is at least
\[
 \frac{m^2u^2}{4}\left(m A_{m-1}-\frac{0.67u}{m}\right)-0.32-0.56/m
 \ \ge\ 4(0.279-2.68/m^2)-0.32-0.56/m>0.77.
\]
The cubic expression is increasing on this interval. This proves the location by Lemma~\ref{barriers}. On the full interval \eqref{circlebound} gives $E_m(u)\le A_{m-1}+0.33/m^3$ by dropping the nonnegative gain before the two constant costs. Together with the lower bound at $x$ and Corollary~\ref{rate} this gives the claimed error relative to $\beta/(m-1)$.

\paragraph{Degrees four through sixty-two.}
Use the data in \texttt{corner-witnesses.jsonl}, checked by \texttt{corner\_bounds.py}. In each of the thirty rows take the indicated $x,z$. Use the first node list for a lower bound $L$ at $x$ and the second for $B$ at zero in degree $m-2$. On nodes $t_i$ the bound for a function $f$ is
\[
  \left|\sum_i a_i f(t_i)\right|/\sum_i|a_i|,
                 \qquad a_i=1/\prod_{j\ne i}(t_i-t_j).
\]
There are two more nodes than the degree. For upper bounds $U,J,A^+$ use the three recorded polynomials for $e_m,E_m(z),e_{2m-2}$, respectively, doubling the last bound so $A^+\ge A_{m-1}$. All polynomials have rational Chebyshev coefficients. Split at the corner and write the error on each side in the Bernstein basis on $[0,1]$. For monomial coefficients $c_i$ in degree $n$, coefficient $j$ in that basis is
$\sum_{i\le j}c_i\binom ji/\binom ni$. Bound the absolute error by the maximum absolute coefficient. If necessary bisect by repeated averaging of adjacent coefficients and apply the test to each half. The checker verifies both sides of all ninety approximations by integer comparisons.

Each row satisfies \eqref{firstside} and \eqref{secondside}. For $m=4,6$ the last quantity in \eqref{secondside} exceeds one, which alone excludes a competing peak since $E_m(1)=0$. For $m\ge8$ the checker also verifies
\[
 m A^+>0.67/m,\quad
 m^3(A^+-L)+0.35+0.56/m<4(m A^+-0.67/m).
\]
Substitute $A^+$ into Lemma~\ref{twocorners} and use $m^2(1-\alpha)\ge4$ for $u\ge4/m$. This completes the comparison at every degree. For convex $1$-Lipschitz functions Theorem~\ref{extreme} now gives the two shifts, and the slope bound forces the affine term to be constant.
\end{proof}

Two equal peaks allow a new possibility for a nearly extremal convex function. Its second derivative could put substantial mass near both. To rule this out we recenter a pair of corners and use the smaller error for even functions.

\begin{corollary}\label{localization}
There is an absolute $C$ with the following property in every degree $m\ge1$. Set $q=u_m$ for even $m$ and $q=0$ otherwise. For the representing probability $\nu$ of a convex $1$-Lipschitz function $f$ in Corollary~\ref{convex}, if $\dist_\infty(f,\pp_m)\ge(1-\delta)M_m$, then
\[
 \min_{r=\pm q}\int (u-r)^2\dd\nu(u)\le C\delta,\qquad
 \min_{r=\pm q}\inf_b\|f-F_r-b\|_\infty\le\sqrt{C\delta}.
\]
\end{corollary}
\begin{proof}\proofmark{localization}
It suffices to consider even degree. First we show $1-E_m(u)/M_m\ge c(u-q)^2$ on $[0,1]$ for an absolute $c>0$. Up to the first positive tip (or $1$ for $m=2$), integrate \eqref{curvature} from $q$. For $u>q$ this gives $E'_m/E_m\le(q-u)/(1-u^2)$, with the reverse inequality for $u<q$. The adjacent affine pieces satisfy the same bounds since their logarithmic derivatives are $-1/(1-u)$ on the right and $1/(1+u)$ on the left. Thus $E_m/M_m\le\exp(-(u-q)^2/2)$.

Beyond that tip, finitely many degrees are covered by compactness and Theorem~\ref{winner}. For $m\ge64$ repeat Lemma~\ref{barriers} with $L$ reduced by $0.01/m^3$. The bound on $mL$ now has $0.93$ in place of $0.92$, both ratios still exceed their stated thresholds, and the last gain exceeds $0.78$. Thus $M_m-E_m\ge0.01/m^3$, enough through $5/m$. For $u\ge5/m$, \eqref{circlebound} gives
\[
 m^3(M_m-E_m(u))\ge (0.279-0.67/m)(mu)^2/4-1.09-0.56/m
 \ge 0.02(mu)^2 .
\]
This proves the bound since $mM_m$ is bounded.

By Corollary~\ref{rate} and Theorem~\ref{winner}, $m(M_m/e_m-1)\to1$ along even degrees. Fix $0<h<1$ with $M_m/e_m\ge1+2h/m$ for all of them. Pair any $u\ge0$ and $v\le0$. If either misses its corresponding peak by more than $h/m$, the average of $F_u,F_v$ has relative deficit at least $ch^2/(2m^2)$. Otherwise this average is even about $a=(u+v)/2$, with $|a|\le h/m$. On the interval of radius $1+h/m$ about that centre its approximation error is at most $(1+h/m)e_m$ by scaling Corollary~\ref{convex} in degree $m+1$ and symmetrizing. Thus every pair costs at least a constant times $m^{-2}$ in relative deficit.

Split $\nu$ by sign, assigning zero to the positive side. Pair the entire smaller part of mass $p$ with an equal mass from the larger part, using the product of their normalized laws. Convexity of the distance gives $p/m^2\le C_1\delta$. For $r$ on the majority side, the integral in the statement is at most $2\delta/c+8pq^2$, by the single-corner estimate. Use $q<4/m$ and Cauchy--Schwarz.
\end{proof}

\subsection{Stability of the two laws}
The stability of the functions above has an absolute constant.
For the laws we fix the degree, and allow errors in the moments.
Write $W_1$ for minimum mean absolute displacement.

\begin{theorem}\label{dualstable}
Let $f$ be as in Theorem~\ref{extreme}, with the affine part
removed, so $f=\int F_u\dd\nu(u)$ and $\|\nu\|_{\rm TV}\le1$.
Let $P,Q$ be probabilities on $[-1,1]$ with differences of moments
of orders $1,\ldots,m$ bounded in modulus by $\epsilon$. If
$\int f\dd(P-Q)\ge 2(1-\delta)M_m$, $\delta,\epsilon\ge0$, then
for some maximizing $r$ and sign $\sigma$, with extremal laws
$P_*,Q_*$ ordered for $\sigma F_r$,
\[
 \|f-\sigma F_r\|_\infty+
 W_1(P,P_*)+W_1(Q,Q_*)\le C_m\sqrt{\delta+\epsilon}.
\]
Under exact moment matching the affine part may be arbitrary
and the norm is taken modulo affine functions.
The exponent cannot be increased even for exact moments.
\end{theorem}

\begin{proof}\proofmark{dualstable}
Put $\mu=(P-Q)/2$ and $\eta=\delta+\epsilon$. The best polynomials
$p_u$ have uniformly bounded coefficients at fixed degree, by norm
equivalence. Thus $s\int F_u\dd\mu\le E_m(u)+O_m(\epsilon)$
for both signs $s$. We may assume $\eta$ small. Integrating the
deficits against $|\nu|$, with $s=\sgn(\dd\nu/\dd|\nu|)$, gives
\[
 1-\|\nu\|_{\rm TV}=O_m(\eta),\qquad
 \int \left(M_m-s\int F_u\dd\mu\right)\dd|\nu|(u)=O_m(\eta).
\]
The integrand is bounded below by $-O_m(\epsilon)$. Choose one
$(u,s)$ with deficit $O_m(\eta)$. By the single-corner bounds in
Theorem~\ref{conjecture} and the proof of Corollary~\ref{localization},
$|u-r|=O_m(\sqrt\eta)$ for a maximizing $r$. Set $\sigma=s$.

Near $r$ the $m+2$ contacts move analytically with $u$
\cite[Section 3]{dlo}. For each sign, the deficit of the signed
error $\pm\sigma(F_u-p_u)$ from $E_m(u)$ dominates a positive
constant times squared distance to the contacts of that sign,
uniformly near $r$. Indeed the endpoint and corner slopes are
strict. At each smooth interior contact the curvature is nonzero.
Otherwise the stationary zero of the derivative would have
multiplicity at least three. Rolle's theorem on the two sides
already accounts for at least $m-3$ zeros of $p_u''$ between
stationary contacts, leaving no room for this double zero.
The case $m=1$ is linear on each side. Compactness away from the
contacts completes the bound.

The sum of these two nonnegative deficits integrated against
$P,Q$, respectively, is $O_m(\eta)$. Move each law to its nearest
contacts of the prescribed sign, then move those atoms to the
contacts at $r$. The total $W_1$ cost is $O_m(\sqrt\eta)$.
On these fixed atoms the signed weights now annihilate degrees
zero through $m$ up to $O_m(\sqrt\eta)$. Their normalization on
the positive atoms is exact. This square system is nonsingular
since the Vandermonde nullspace is the alternating line. Hence the
weights differ by $O_m(\sqrt\eta)$ from those of the ordered
extremal laws, proving the two transport bounds.

For this extremal pair no other signed maximizing corner attains
the same oriented gap, by the common-support argument in
Theorem~\ref{extreme}. Compactness and the transport bounds
therefore give a fixed positive deficit for all other signs or
outside a small neighbourhood of $r$. Their total $|\nu|$-mass
is $O_m(\eta)$. Inside that neighbourhood the single-corner
bound gives second moment about $r$ of order $O_m(\eta)$.
Cauchy--Schwarz gives the assertion for $f$.

For sharpness take a nearby corner $F_u$ with its own alternating
laws. The relative deficit is $O_m((u-r)^2)$ by analyticity.
The moving corner atom has mass bounded below by interpolation
and must travel at least $|u-r|$ to the corresponding extremal
support. Other extremal pairs stay a positive distance away.
\end{proof}

\paragraph{Open question.}
Are the heights of all the local maxima on $[0,1)$ strictly decreasing as their positions increase, in every degree? Theorems~\ref{conjecture} and~\ref{winner} compare the first with all the others. Farther out one would need estimates adapted to the positions of both peaks.
\clearpage
\appendix
\section{Coefficients for the angular comparison}
\begin{table}[H]\centering
\caption{Entries are $1000(A_0,B_0,d)$ for $1+r/4\le t\le 1+(r+1)/4$. Each degree range uses the same triple throughout a row. Empty cells lie beyond the permitted shifts. For $10\le t\le28$ use $(A_0,B_0,d)=(0,0,t^2/10)$.}
\label{params}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}r*{5}{@{\hspace{8pt}}rrr}@{}}
\toprule
$r$ & \multicolumn{3}{c}{$m=3$} & \multicolumn{3}{c}{$m=5$} & \multicolumn{3}{c}{$m=7$} & \multicolumn{3}{c}{$9\le m\le13$} & \multicolumn{3}{c}{$m\ge15$}\\
\midrule
0 & 62 & 133 & 1281 & 175 & 133 & 1562 & 192 & 105 & 1536 & 198 & 75 & 1504 & 172 & -1 & 1366\\
1 & -6 & 408 & 1887 & 25 & 370 & 2021 & 34 & 362 & 2128 & 46 & 367 & 2271 & 54 & 355 & 2421\\
2 & -52 & 99 & 1312 & -21 & 6 & 1391 & -7 & -62 & 1388 & 19 & -160 & 1299 & 36 & -264 & 1259\\
3 & -72 & -43 & 988 & -37 & -146 & 1058 & -59 & -94 & 1356 & -26 & -207 & 1234 & -26 & -279 & 1278\\
4 & -159 & -75 & 981 & -138 & -161 & 1163 & -131 & -210 & 1245 & -107 & -291 & 1211 & -98 & -385 & 1228\\
5 & -259 & -105 & 1003 & -259 & -225 & 1160 & -256 & -298 & 1208 & -234 & -350 & 1244 & -212 & -433 & 1277\\
6 & -333 & -145 & 1189 & -380 & -213 & 1408 & -379 & -260 & 1524 & -367 & -314 & 1574 & -353 & -396 & 1639\\
7 & -343 & -206 & 1592 & -438 & -191 & 1937 & -472 & -239 & 2065 & -476 & -284 & 2136 & -476 & -367 & 2220\\
8 & -315 & -272 & 2187 & -474 & -200 & 2352 & -546 & -224 & 2481 & -563 & -240 & 2557 & -556 & -306 & 2593\\
9 & -260 & -364 & 2925 & -482 & -226 & 3076 & -532 & -181 & 3222 & -554 & -162 & 3317 & -621 & -219 & 3589\\
10 & -209 & -371 & 3454 & -384 & -120 & 3332 & -416 & -93 & 3360 & -431 & -88 & 3360 & -429 & -147 & 3327\\
11 & 81 & -517 & 4286 & -180 & -269 & 4091 & -231 & -220 & 4125 & -257 & -206 & 4153 & -274 & -137 & 4011\\
12 & 209 & -255 & 3515 & 31 & -370 & 4602 & -49 & -184 & 4394 & -97 & -129 & 4418 & -130 & -3 & 4184\\
13 & 239 & -66 & 2505 & 195 & -196 & 4517 & 131 & -131 & 4655 & 70 & -32 & 4661 & 42 & 146 & 4429\\
14 & 291 & -22 & 2130 & 359 & -27 & 4461 & 305 & -51 & 5019 & 252 & 62 & 5041 & 237 & 195 & 5027\\
15 &  &  &  & 451 & 59 & 4165 & 413 & 51 & 4759 & 365 & 175 & 4811 & 364 & 350 & 4790\\
16 &  &  &  & 583 & 171 & 4281 & 571 & 183 & 5062 & 538 & 281 & 5312 & 559 & 432 & 5560\\
17 &  &  &  & 641 & 205 & 4222 & 662 & 316 & 4723 & 617 & 367 & 5099 & 618 & 583 & 5238\\
18 &  &  &  & 694 & 272 & 4854 & 774 & 370 & 5522 & 752 & 435 & 5977 & 762 & 628 & 6343\\
19 &  &  &  & 740 & 371 & 5611 & 824 & 392 & 6350 & 827 & 469 & 6713 & 840 & 650 & 7113\\
20 &  &  &  & 706 & 466 & 6532 & 780 & 381 & 7338 & 803 & 433 & 7723 & 841 & 614 & 8184\\
21 &  &  &  & 545 & 578 & 8306 & 639 & 525 & 8936 & 677 & 524 & 9235 & 719 & 658 & 9616\\
22 &  &  &  & 221 & 753 & 9610 & 388 & 528 & 9288 & 446 & 490 & 9447 & 510 & 516 & 9695\\
23 &  &  &  & -168 & 818 & 10378 & 49 & 603 & 10892 & 146 & 651 & 11199 & 193 & 570 & 10990\\
24 &  &  &  & -458 & 586 & 9817 & -225 & 521 & 10535 & -87 & 445 & 10633 & -30 & 334 & 10475\\
25 &  &  &  & -527 & 285 & 7665 & -507 & 470 & 11612 & -365 & 388 & 11899 & -303 & 242 & 11887\\
26 &  &  &  & -558 & 102 & 6030 & -666 & 332 & 11679 & -562 & 221 & 11917 & -518 & -78 & 11657\\
27 &  &  &  & -600 & 29 & 5844 & -853 & -64 & 10518 & -759 & -119 & 11325 & -713 & -353 & 11665\\
28 &  &  &  &  &  &  & -969 & -204 & 11014 & -940 & -253 & 12183 & -927 & -525 & 12819\\
29 &  &  &  &  &  &  & -994 & -329 & 10737 & -995 & -371 & 11900 & -991 & -678 & 12646\\
30 &  &  &  &  &  &  & -1071 & -482 & 11768 & -1114 & -525 & 13311 & -1102 & -797 & 14454\\
31 &  &  &  &  &  &  & -1061 & -588 & 11865 & -1074 & -564 & 13297 & -1066 & -849 & 14376\\
32 &  &  &  &  &  &  & -979 & -778 & 13977 & -1026 & -744 & 15571 & -1051 & -1004 & 16922\\
33 &  &  &  &  &  &  & -729 & -967 & 16263 & -798 & -844 & 16922 & -882 & -943 & 18025\\
34 &  &  &  &  &  &  & -333 & -1136 & 18320 & -485 & -944 & 18743 & -576 & -952 & 19280\\
35 &  &  &  &  &  &  & 163 & -1207 & 19722 & -74 & -1084 & 21228 & -183 & -969 & 21333\\
\bottomrule
\end{tabular}
\end{table}
\phantomsection
\addressline
\end{document}